\documentclass[reqno, 11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\makeatletter
\renewcommand{\fps@figure}{htbp}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{problem}{Problem}
\newtheorem*{conjecture}{Conjecture}

\newcommand{\C}{\mathbb C}
\newcommand{\Chat}{\widehat{\mathbb C}}
\newcommand{\D}{\mathbb D}
\newcommand{\clD}{\overline{\mathbb D}}
\DeclareMathOperator{\caplog}{cap}

\title{An additive inequality for the hyperbolic metric}
\date{}


\author{Quanyu Tang}
\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, P. R. China}
\email{tangquanyu827@gmail.com}

\begin{document}

\begin{abstract}
Let $H\subset\mathbb C$ be a hyperbolic domain and let $D_1,D_2\subset H$ be simply connected domains. We prove that
$$
\lambda_U(z)+\lambda_H(z) \leq \lambda_{D_1}(z)+\lambda_{D_2}(z)
$$
for every $z\in D_1\cap D_2$, where $U$ is the component of $D_1\cap D_2$ containing $z$ and $\lambda_G$ denotes the hyperbolic density of $G$. In particular, this resolves a conjecture of He and Tang on the additive inequality for the hyperbolic metric.
\end{abstract}

\maketitle

\section{Introduction}

Let $\C$ denote the complex plane, let $\Chat=\C\cup\{\infty\}$ be the
Riemann sphere, and write
\[
    D(a,r)=\{w\in\C:|w-a|<r\},\qquad \D=D(0,1).
\]
A plane domain is called hyperbolic if its complement in $\C$ contains at
least two points. We denote its hyperbolic density by $\lambda_G$ and use
the normalization
\[
    \lambda_{\D}(z)=\frac{1}{1-|z|^2}.
\]
Thus the associated metric has curvature $-4$. If an intersection of
domains is disconnected, its density at a point means the density of the
component containing that point. For background, including conformal
invariance and monotonicity, see Beardon and Minda \cite{BeardonMinda}.

The hyperbolic density increases when a domain decreases. In particular,
the density on an intersection is at least as large as either of the two
original densities. An upper estimate in terms of those densities is a
different matter. The following question of W.~H.~J. Fuchs was recorded
by Brannan and Hayman \cite[Problem~7.73]{BrannanHayman} and later by
Hayman and Lingham \cite[Problem~7.73]{HaymanLingham}.

\begin{problem}
For $R>0$, determine the smallest constant $A=A(R)$ for which
\[
    \lambda_{D_1\cap D_2}(z)
    < A\bigl(\lambda_{D_1}(z)+\lambda_{D_2}(z)\bigr)
\]
holds for all domains $D_1,D_2\subset D(0,R)$ and all
$z\in D_1\cap D_2$.
\end{problem}

He and Tang \cite[Theorems~1.2 and~1.3]{HeTang} showed that no finite
constant works for arbitrary domains, whereas the supremum of
\[
    \frac{\lambda_{D_1\cap D_2}(z)}
         {\lambda_{D_1}(z)+\lambda_{D_2}(z)}
\]
over simply connected domains in a fixed disk is $1$. Their result left
open whether this supremum can be attained. They proposed the following
stronger statement \cite[Conjecture~6.1]{HeTang}.

\begin{conjecture}
Let $D_1,D_2\subsetneq\C$ be simply connected domains with hyperbolic
union. For every $z\in D_1\cap D_2$,
\begin{equation}
    \lambda_{D_1\cap D_2}(z)+\lambda_{D_1\cup D_2}(z)
    \leq \lambda_{D_1}(z)+\lambda_{D_2}(z).
    \label{eq:conjecture}
\end{equation}
\end{conjecture}

The corresponding multiplicative inequality has a longer history.
Solynin \cite[Theorem~2]{Solynin} proved, in a more general setting of
ordered systems of domains, that
\[
    \lambda_{D_1\cap D_2}(z)\lambda_{D_1\cup D_2}(z)
    \leq \lambda_{D_1}(z)\lambda_{D_2}(z)
\]
whenever the union is hyperbolic. A direct proof of this two-domain form
was given by Kraus and Roth \cite[Theorem~1.1]{KrausRoth}. The analogous
multiplicative inequality for logarithmic capacity is due to Renggli
\cite{Renggli}. Solynin also explained \cite[p.~2263]{Solynin} that his
multiplicative estimate did not establish an earlier claim of an
additive bound with coefficient $1$ for arbitrary domains. Simple
connectivity is therefore an essential feature of the present question.

We prove the conjecture in a formulation with a specified ambient domain.

\begin{theorem}
\label{thm:main}
Let $H\subset\C$ be a hyperbolic domain, and let $D_1,D_2\subset H$ be
simply connected domains. If $z\in D_1\cap D_2$ and $U$ is the component
of $D_1\cap D_2$ containing $z$, then
\begin{equation}
    \lambda_U(z)+\lambda_H(z)
    \leq \lambda_{D_1}(z)+\lambda_{D_2}(z).
    \label{eq:main}
\end{equation}
\end{theorem}

Taking $H=D_1\cup D_2$ gives \eqref{eq:conjecture}. Taking $H=D(0,R)$
gives a positive, explicit correction to the simply connected estimate
of He and Tang; see Corollary~\ref{cor:disk}. In particular, their sharp
supremum $1$ is not attained. The ambient domain in
Theorem~\ref{thm:main} need not be simply connected, and no regularity
of the boundaries is assumed.

The capacity estimate needed for the proof is already contained in
Smith's 1974 thesis \cite[Theorem~18.5, p.~115]{Smith}. If two continua
$K_1,K_2$ contain the same closed disk of radius $r$, that theorem gives
\[
    \caplog(K_1\cup K_2)+r
    \leq \caplog(K_1)+\caplog(K_2).
\]
Here a continuum is a nonempty compact connected set; it is
nondegenerate if it contains more than one point. The notation
$\caplog$ denotes logarithmic capacity. The weaker subadditivity estimate for
connected configurations appears in Pommerenke
\cite[Theorem~2]{Pommerenke}; see also Smith \cite[p.~115]{Smith}.
Murai \cite[Corollary~21]{Murai} subsequently gave a proof using
arc-length variations of analytic capacity. More general comparisons
involving an arbitrary compact set and nested continua are considered
in Zhong \cite[Theorems~A and~B]{Zhong}. The argument here uses Smith's earlier theorem.\footnote{Although Smith omits the details of the proof of
Theorem~18.5, the special case required here is also
proved independently in the accompanying Lean~4
formalization.}

Our purpose is to deduce the hyperbolic inequality from this known
capacity comparison. The conversion from density to capacity by
inversion is the same one used by He and Tang
\cite[Lemmas~2.11 and~2.14]{HeTang}. The additional normalization is to
pass first to a universal covering of $H$. The lifts of $D_1$ and $D_2$
are simply connected subdomains of $\D$, so their inverted complements
contain $\clD$. Its capacity $1$, divided by the derivative of the
covering map, becomes the term $\lambda_H(z)$ in \eqref{eq:main}.
Figure~\ref{fig:dependencies} records the dependencies of the proof.

\begin{figure}
\centering
\tikzset{
  result/.style={draw, rounded corners=2pt, align=center,
                 text width=4.25cm, inner sep=6pt, font=\small},
  implication/.style={-{Latex[length=2mm]}, semithick}
}
\begin{tikzpicture}
  \node[result] (smith) at (-2.7,0)
    {Capacity inequality\\Smith~\cite[Theorem~18.5]{Smith}};
  \node[result] (inversion) at (2.7,0)
    {Inversion identity\\Lemma~\ref{lem:inversion}};
  \node[result] (capacity) at (-2.7,-1.45)
    {A common closed disk\\Lemma~\ref{lem:capacity}};
  \node[result] (covering) at (2.7,-1.45)
    {Covering invariance of\\the hyperbolic metric};
  \node[result] (normalized) at (-2.7,-2.9)
    {The normalized inequality\\Lemma~\ref{lem:normalized}};
  \node[result] (main) at (2.7,-2.9)
    {The hyperbolic inequality\\Theorem~\ref{thm:main}};
  \draw[implication] (smith) -- (capacity);
  \draw[implication] (capacity) -- (normalized);
  \draw[implication] (inversion.west) -- (0,0)
      -- (0,-2.05) -- (normalized.north east);
  \draw[implication] (normalized) -- (main);
  \draw[implication] (covering) -- (main);
\end{tikzpicture}
\caption{The capacity input and the two conformal normalizations.}
\label{fig:dependencies}
\end{figure}

\subsection*{Organization}
Section~\ref{sec:capacity} recalls the capacity comparison and proves
the normalized inequality in the unit disk.
Section~\ref{sec:hyperbolic} completes the covering argument, derives
the strict upper estimate, and recalls an equality example.

\subsection*{Formalization}

Theorem~\ref{thm:main} has been fully formalized in Lean~4
using Mathlib, including the capacity comparison required
in its proof. The formal proof depends only on the
standard axioms \texttt{propext}, \texttt{Classical.choice},
and \texttt{Quot.sound}, and has been verified by Lean,
NanoDa, and con-ron through the Palomar Comparator.
The formalized theorem is named
\texttt{HeTang.ambient\_additive}.
The source code is available at
\url{https://github.com/QuanyuTang/he-tang-hyperbolic-density-Palomar}.

\subsection*{Statement on AI usage}

The author acknowledges the use of AI tools for exploratory
discussions and language refinement during the preparation
of this work. ChatGPT assisted in developing certain
technical arguments in the proof of the main theorem.
The Lean~4 formalization was developed using OpenAI's Codex.

\section{Capacity and normalization}
\label{sec:capacity}

For a nonempty compact set $K\subset\C$, let $\Omega_K$ be the component
of $\Chat\setminus K$ containing $\infty$. Its logarithmic capacity is
\[
    \caplog(K)
    =\exp\left(
       -\inf_{\mu\in\mathcal P(K)}
        \iint\log\frac{1}{|u-v|}\,d\mu(u)\,d\mu(v)
      \right),
\]
where $\mathcal P(K)$ is the set of Borel probability measures on $K$
and $\exp(-\infty)=0$. Its analytic capacity is
\[
    \gamma(K)=\sup_f\left|\lim_{w\to\infty}wf(w)\right|,
\]
where the supremum is over holomorphic functions on $\Omega_K$ with
$f(\infty)=0$ and $|f|\leq1$. For a continuum, these two capacities
agree; see Smith \cite[Proposition~4.1]{Smith}. For a nondegenerate
continuum, their common value is the coefficient $c>0$ in
$g(w)=cw+O(1)$ as $w\to\infty$, where
$g:\Chat\setminus\clD\to\Omega_K$ is conformal and
$g(\infty)=\infty$. In particular,
\[
    \caplog\bigl(\overline{D(a,r)}\bigr)=r.
\]
These standard descriptions of logarithmic capacity are discussed in
Ransford \cite[Chapter~5]{Ransford}.

The following special case of Smith's theorem is the only capacity
inequality needed below.

\begin{lemma}
\label{lem:capacity}
Let $K_1,K_2\subset\C$ be continua, and suppose that
$\overline{D(a,r)}\subset K_1\cap K_2$ for some $a\in\C$ and $r>0$.
Then
\begin{equation}
    \caplog(K_1\cup K_2)+r
    \leq\caplog(K_1)+\caplog(K_2).
    \label{eq:capacity}
\end{equation}
\end{lemma}

\begin{proof}
Smith's theorem \cite[Theorem~18.5, p.~115]{Smith} gives
\[
    \gamma(E_1\cup E_2)+\gamma(F)
    \leq\gamma(E_1)+\gamma(E_2)
\]
for compact sets $E_1,E_2,F$ with $F\subset E_1\cap E_2$, provided that
each of $E_1,E_2,E_1\cup E_2,F$ has at most two connected components.
Apply this with $E_j=K_j$ and $F=\overline{D(a,r)}$. The four sets are
continua, since $K_1$ and $K_2$ meet. Replacing analytic capacity by
logarithmic capacity gives \eqref{eq:capacity}.
\end{proof}

We include the inversion calculation to specify the normalization.
It is also the identity used in \cite[Lemma~2.11]{HeTang}.

\begin{lemma}
\label{lem:inversion}
Let $K\subset\C$ be a continuum containing $\clD$. Define
$\iota(w)=1/w$ on $\Chat$, with $\iota(0)=\infty$ and
$\iota(\infty)=0$, and put $G=\iota(\Omega_K)$. Then
\begin{equation}
    \lambda_G(0)=\caplog(K).
    \label{eq:inversion}
\end{equation}
\end{lemma}

\begin{proof}
The exterior component of a continuum is simply connected as a domain
in the sphere. Thus $G$ is a simply connected subdomain of $\D$
containing $0$. Let $f:\D\to G$ be the conformal map normalized by
$f(0)=0$ and $f'(0)>0$. The map
\[
    w\longmapsto\frac{1}{f(1/w)}
       =\frac{w}{f'(0)}+O(1)
       \qquad(w\to\infty)
\]
maps $\Chat\setminus\clD$ conformally onto $\Omega_K$.
Its leading coefficient is $\caplog(K)$.
Conformal invariance of the hyperbolic metric gives
$\lambda_G(0)f'(0)=1$, which proves \eqref{eq:inversion}.
\end{proof}

The common disk in Lemma~\ref{lem:capacity} now gives the required
additive term after inversion.

\begin{lemma}
\label{lem:normalized}
Let $G_1,G_2\subset\D$ be simply connected domains containing $0$,
and let $G$ be the component of $G_1\cap G_2$ containing $0$. Then
\begin{equation}
    \lambda_G(0)+1
    \leq\lambda_{G_1}(0)+\lambda_{G_2}(0).
    \label{eq:normalized}
\end{equation}
\end{lemma}

\begin{proof}
With $\iota$ as in Lemma~\ref{lem:inversion}, set
\[
    K_j=\iota(\Chat\setminus G_j),\qquad j=1,2.
\]
Each $K_j$ is a bounded continuum: the spherical complement of $G_j$
is connected, and a neighborhood of $0$ lies in $G_j$.
The inclusion $G_j\subset\D$ gives $\clD\subset K_j$.
Moreover,
\[
    \Chat\setminus(K_1\cup K_2)=\iota(G_1\cap G_2),
\]
whose component containing $\infty$ is $\iota(G)$.
Applying \eqref{eq:inversion} to $K_1,K_2$ and $K_1\cup K_2$ yields
\[
    \lambda_{G_j}(0)=\caplog(K_j),\qquad
    \lambda_G(0)=\caplog(K_1\cup K_2).
\]
Inequality \eqref{eq:capacity} with $a=0$ and $r=1$ is therefore
exactly \eqref{eq:normalized}.
\end{proof}

\section{The hyperbolic inequality}
\label{sec:hyperbolic}

For a holomorphic covering map $p:X\to Y$ between hyperbolic domains,
covering invariance takes the form
\[
    \lambda_X(w)=\lambda_Y(p(w))|p'(w)|;
\]
see \cite{BeardonMinda}. This allows us to use the normalization of
Lemma~\ref{lem:normalized} even when the ambient domain has holes.

We can now prove Theorem~\ref{thm:main}.

\begin{proof}
Fix $z\in D_1\cap D_2$, and choose a universal covering map
\[
    \pi:\D\longrightarrow H,\qquad \pi(0)=z.
\]
For $j=1,2$, let $G_j$ be the component of $\pi^{-1}(D_j)$ containing
$0$. By path lifting, the restriction $\pi|_{G_j}$ is a covering of
$D_j$. Since $D_j$ is simply connected, this restriction is
biholomorphic.

Let $G$ be the component of $G_1\cap G_2$ containing $0$.
The restriction $\pi|_G$ is biholomorphic onto $U$.
Indeed, it is injective because $G\subset G_1$. To see that it maps
onto $U$, join $z$ to any point of $U$ by a path in $U$.
The lift starting at $0$ lies in both $G_1$ and $G_2$, hence in $G$.

Set $\alpha=|\pi'(0)|>0$. Covering invariance gives
\[
    \lambda_{G_j}(0)=\alpha\lambda_{D_j}(z),\qquad
    \lambda_G(0)=\alpha\lambda_U(z),\qquad
    1=\alpha\lambda_H(z).
\]
Substituting these identities into \eqref{eq:normalized} and dividing
by $\alpha$ proves \eqref{eq:main}.
\end{proof}

The original disk setting admits an explicit correction term.

\begin{corollary}
\label{cor:disk}
Let $R>0$, let $D_1,D_2\subset D(0,R)$ be simply connected domains,
and let $z\in D_1\cap D_2$. Let $U$ be the component of
$D_1\cap D_2$ containing $z$.
Then
\begin{equation}
    \lambda_U(z)
    \leq\lambda_{D_1}(z)+\lambda_{D_2}(z)
        -\frac{R}{R^2-|z|^2}.
    \label{eq:disk}
\end{equation}
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:main} with $H=D(0,R)$ and use
\[
    \lambda_{D(0,R)}(z)=\frac{R}{R^2-|z|^2}.
\qedhere\]
\end{proof}

The term subtracted in \eqref{eq:disk} is strictly positive. Thus
\[
    \lambda_{D_1\cap D_2}(z)
    <\lambda_{D_1}(z)+\lambda_{D_2}(z)
\]
for every pair in the simply connected disk setting. Together with
the sharpness result of \cite[Theorem~1.3]{HeTang}, this shows that the
supremum $1$ is never attained, as anticipated in
\cite[Section~6]{HeTang}.

Equality in the four-domain inequality is nevertheless possible even
when neither domain contains the other. The following example is due
to He and Tang \cite[Remark~6.2]{HeTang}. For $0<a<1$, put
\[
    D_+=\D\setminus[a,1),\qquad
    D_-=\D\setminus(-1,-a].
\]
Their union is $\D$, and their densities at $0$ are
\[
    \lambda_{D_+}(0)=\lambda_{D_-}(0)=\frac{(1+a)^2}{4a},\qquad
    \lambda_{D_+\cap D_-}(0)=\frac{1+a^2}{2a}.
\]
Since $\lambda_{\D}(0)=1$, these values satisfy equality in
\eqref{eq:conjecture}.

\end{document}